\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.16in,top=1in,bottom=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdfauthor={KeSuu},
  pdftitle={Three colours suffice for prescribed degree parities in distance-hereditary graphs},
  pdflang={en-GB}
}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbb{F}_2}
\newcommand{\W}{\mathbb{F}_2^2}
\newcommand{\st}{\mathcal{R}}
\newcommand{\U}{\mathsf{U}}
\newcommand{\J}{\mathsf{J}}
\newcommand{\Fj}{\mathsf{F}}
\newcommand{\orb}[1]{\mathsf{#1}}
\newcommand{\oddchi}{\chi_{\mathrm{odd}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{\vspace{-1.7em}Three colours suffice for prescribed degree parities\\
       in distance-hereditary graphs}
\author{KeSuu}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $G$ be a distance-hereditary graph and let $S\subseteq V(G)$ meet
each connected component in an even number of vertices. We prove that
$G$ has a colouring with at most three colours in which a vertex has
an odd number of neighbours of its own colour if and only if it lies
in $S$. The condition on $S$ is necessary for any number of colours.
Taking $S=V(G)$ gives a sharp upper bound of three on the odd chromatic
number of distance-hereditary graphs whose components have even order,
answering a question of Belmonte and Sau. The proof represents the
colours by the nonzero vectors of $\mathbb{F}_2^2$ and uses the five
orbits of boundary states under changes of basis.
\end{abstract}

\section{Introduction}

All graphs are finite, simple and undirected. An induced subgraph is
\emph{odd} if each of its vertices has odd degree in that subgraph.
The \emph{odd chromatic number} $\oddchi(G)$ is the least number of
parts in a partition of $V(G)$ into sets inducing odd subgraphs.
By a theorem of Scott~\cite{Scott}, such a partition exists if and
only if every connected component of $G$ has even order.

Belmonte and Sau~\cite[Corollary~1]{BS} proved that three parts suffice
for cographs and that this bound is sharp. They asked for an upper
bound for distance-hereditary graphs~\cite[Section~6]{BS}. A graph is
\emph{distance-hereditary} if every connected induced subgraph preserves
the distances between its vertices. Belmonte, Harutyunyan, K\"ohler and
Melissinos~\cite[Figure~1]{BHKM} also listed this case as open.

Three colours suffice for this larger class as well. In the following
theorem, $\ell(v)$ prescribes the parity of the degree
of $v$ within its colour class. Adjacent vertices may have the same
colour, and some colours may go unused.

\begin{theorem}\label{thm:main}
Let $G$ be a distance-hereditary graph and let $\ell:V(G)\to\F$.
There is a colouring $c:V(G)\to\{1,2,3\}$ satisfying
\begin{equation}\label{eq:goal}
 \bigl|\{u\in N_G(v):c(u)=c(v)\}\bigr|\equiv\ell(v)\pmod 2
 \qquad(v\in V(G))
\end{equation}
if and only if $\sum_{v\in V(C)}\ell(v)=0$ in $\F$ for every connected
component $C$ of $G$.
\end{theorem}

\begin{corollary}\label{cor:odd}
If every component of a distance-hereditary graph $G$ has even order,
then $\oddchi(G)\leq 3$. Equality holds for $K_{2,2,2}$.
\end{corollary}

\begin{proof}
Take $\ell\equiv 1$ in Theorem~\ref{thm:main}. For equality, consider
the cograph $K_{2,2,2}$ used by Belmonte and Sau~\cite{BS}. It is
connected and distance-hereditary. Let $H$ be a nonempty odd induced
subgraph of order $m$. By the handshaking lemma, $m$ is even. If $H$
meets a part of the tripartition in $a>0$ vertices, each of them
has degree $m-a$ in $H$. Thus $a$ is odd and hence equals one. It follows
that $m\leq 3$, so $m=2$. The six vertices therefore require three
colours, and the edges of any perfect matching give such a partition.
\end{proof}

For general graphs, a theorem of Gutin and Yeo~\cite{GY} on perfect
forests gives a partition realising any prescription that satisfies
the component condition, with no restriction on the number of parts.
Liu~\cite{Liu} studies how many parts are needed in the worst case
for a graph of given order. Belmonte, Bravo, K\"ohler and M\"uller~\cite{BBKM}
study related parity constraints from the point of view of computational
complexity. A different use of the term \emph{odd colouring} occurs
in~\cite{HKTB}, where the colouring is proper and some colour must
occur an odd number of times in the neighbourhood of each non-isolated
vertex.

On any class closed under adding pendant vertices, a uniform bound for
odd partitions also holds for arbitrary prescriptions satisfying the
component condition. To see this, attach a leaf to each vertex $v$ with
$\ell(v)=0$. Each component now has even order, since it originally
contained an even number of vertices with $\ell(v)=1$. In an odd
partition each leaf must lie in the same part as its neighbour.
Deleting the leaves therefore changes the degree parity precisely at
the vertices prescribed even degree. The converse follows by taking
$\ell\equiv 1$. We prove Theorem~\ref{thm:main} directly on the original graph.

\section{Boundary states}\label{sec:pieces}

The necessity of the condition in Theorem~\ref{thm:main} follows by
summing~\eqref{eq:goal} over a component. Each monochromatic edge
contributes twice. For the converse, fix a component and put
\[
 \epsilon(v)=\deg_G(v)+\ell(v)\quad\text{in }\F.
\]
Then $\epsilon(v)$ is the required parity of the number of neighbours
whose colour differs from that of $v$. The sum of $\epsilon$ over the
component is zero by the handshaking lemma. We keep these values of
$\epsilon$ fixed as we decompose the graph.

Use the three elements of $L=\W\setminus\{0\}$ as colours and write
$[x,y]$ for the determinant of $x,y\in\W$. Two distinct elements of $L$
form a basis of $\W$, so for $x,y\in L$ we have $[x,y]=1$ exactly when
$x\ne y$. By bilinearity, the parity of the number of neighbours of $v$
coloured differently from $v$ is
\[
 \sum_{u\in N_G(v)}[d_v,d_u]
   =\left[d_v,\sum_{u\in N_G(v)}d_u\right],
\]
where $d_u$ denotes the colour of $u$. Thus the vector sum of the
neighbours' colours contains all the information we need at $v$.

\paragraph{The decomposition.}
A \emph{piece} consists of a graph $H$ and a nonempty set
$X\subseteq V(H)$, its \emph{boundary}. A leaf of the decomposition is
a single vertex, which forms its own boundary. We combine two disjoint
pieces $(H_1,X_1)$ and $(H_2,X_2)$ by retaining all their edges and
using one of the following operations. Here $X_1\times X_2$ denotes
all edges with one end in each boundary.
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
 \toprule
 \text{Operation}&\text{Edges added}&\text{New boundary}\\ \midrule
 \U  &\varnothing&X_1\cup X_2\\
 \J  &X_1\times X_2&X_1\cup X_2\\
 \Fj &X_1\times X_2&X_1\\ \bottomrule
\end{array}
\]

Since $\U$ leaves the two pieces disconnected from each other, the root
of a decomposition of a connected graph with at least two vertices must
be $\J$ or $\Fj$.

Every connected distance-hereditary graph has such a binary
decomposition. By Bandelt and Mulder~\cite{BM}, we can construct it
from one vertex by successively adding a pendant vertex, a true twin
or a false twin. To add a vertex $w$ at $v$, replace the leaf for $v$
by the ordered pair of leaves $v,w$. With $\U$ or $\J$, the two
vertices remain together on the boundary until some higher operation
removes them both. They therefore acquire exactly the same neighbours
outside the pair. The operation $\U$ makes $w$ a false twin of $v$,
and $\J$ makes it a true twin. With $\Fj$, only $v$ remains on the
boundary, so $w$ has $v$ as its sole neighbour.

\paragraph{The boundary relation.}
All vertices of $X$ acquire the same neighbours outside $H$, and no
vertex of $V(H)\setminus X$ acquires any. Let $s$ stand for the sum
of the colours of these outside neighbours. Define $\st(H,X)$ to be
the set of pairs $(T,s)\in\W\times\W$ for which some assignment of
colours $d_v\in L$ satisfies
\begin{equation}\label{eq:boundary}
 T=\sum_{v\in X}d_v,\qquad
 \left[d_v,\sum_{u\in N_H(v)}d_u+\mathbf 1_{\{v\in X\}}s\right]
       =\epsilon(v)\quad(v\in V(H)).
\end{equation}
At the root there are no outside neighbours, so we seek a pair with $s=0$.

Write $\tau=\sum_{v\in V(H)}\epsilon(v)$. On summing the determinant
equations in~\eqref{eq:boundary}, the two contributions from each
internal edge cancel, leaving $[T,s]=\tau$. Every invertible linear map
on $\W$ permutes $L$ and has determinant one. Applying the same map
to all colours and to $s$ shows that $\st(H,X)$ is a union of orbits
under the simultaneous action on $T$ and $s$. There are five orbits,
listed below with $a,b\in L$ and $a\ne b$.
\[
\begin{array}{c@{\quad}ccccc}
 \toprule
 \text{Orbit}&\orb O&\orb A&\orb B&\orb C&\orb D\\ \midrule
 (T,s)&(0,0)&(0,a)&(a,0)&(a,a)&(a,b)\\
 {[T,s]}&0&0&0&0&1\\ \bottomrule
\end{array}
\]
If one pair in a column occurs, every pair in that column occurs.
In particular, we may prescribe the same nonzero value of $s$ in
two pieces whenever their respective orbits allow it.

\section{Induction on the decomposition}\label{sec:induction}

At the root we need $\orb O$ or $\orb B$, the two orbits with $s=0$.
This need not hold for every piece with $\tau=0$. For instance,
two isolated vertices with $\epsilon=1$ at both have total zero,
but neither can have a differently coloured neighbour within the piece.

For the induction, consider a relation $\st$ that is a union of orbits
on which $[T,s]$ has the constant value $\tau$. We call $\st$
\emph{sufficient} if it contains
\begin{itemize}
 \setlength{\itemsep}{0pt}
 \item $\orb D$ when $\tau=1$,
 \item at least two of $\orb A,\orb B,\orb C$ when $\tau=0$.
\end{itemize}
We call a sufficient relation odd if $\tau=1$ and even if $\tau=0$.
A leaf has $T=d_v\ne 0$, so its relation is $\orb D$ for $\epsilon(v)=1$
and $\orb B\cup\orb C$ for $\epsilon(v)=0$. Both are sufficient.

\begin{lemma}\label{lem:add}
Let $\st_1,\st_2$ be sufficient relations of parities $\tau_1,\tau_2$.
Their sum at a common outside vector,
\[
 \st_1\star\st_2=
 \{(T_1+T_2,s):(T_1,s)\in\st_1,\ (T_2,s)\in\st_2\},
\]
is sufficient of parity $\tau_1+\tau_2$. If the sum is even, it contains
$\orb O$ or both $\orb A$ and $\orb C$.
\end{lemma}

\begin{proof}
Linearity gives $[T_1+T_2,s]=\tau_1+\tau_2$ and ensures that the sum
is a union of orbits. Fix $s\ne 0$. An odd relation allows both vectors
outside $\{0,s\}$ as first coordinates. An even relation allows at
least one of $0,s$, since it contains $\orb A$ or $\orb C$.

If both relations are odd, equal choices give $T_1+T_2=0$ and distinct
choices give $T_1+T_2=s$. Hence the sum contains $\orb A$ and $\orb C$.
If just one relation is odd, adding either $0$ or $s$ permutes the two
vectors outside $\{0,s\}$, giving $\orb D$.

Suppose both relations are even. If both contain $\orb B$, take $s=0$.
Equal nonzero choices give $\orb O$, and distinct nonzero choices give
$\orb B$. Taking $s\ne 0$ again gives at least one of $\orb A,\orb C$.
If one relation lacks $\orb B$, it contains both $\orb A$ and $\orb C$.
For $s\ne 0$ we may therefore choose either $0$ or $s$ in that relation.
Holding the other choice fixed in $\{0,s\}$ gives both $0$ and $s$ as
sums. Thus both $\orb A$ and $\orb C$ occur.
\end{proof}

\begin{lemma}\label{lem:root}
Every piece in the decomposition has a sufficient boundary relation.
If the operation at its root is $\J$ or $\Fj$ and $\tau=0$, then its
relation contains $\orb O$ or $\orb B$.
\end{lemma}

\begin{proof}
Let $(T,s)$ be the state at a node and $(T_i,s_i)$ the states of its
two children. The definitions give the following rules.
\begin{equation}\label{eq:rules}
\begin{array}{c@{\qquad}ccc}
 \toprule &T&s_1&s_2\\ \midrule
 \U  &T_1+T_2&s&s\\
 \J  &T_1+T_2&s+T_2&s+T_1\\
 \Fj &T_1&s+T_2&T_1\\ \bottomrule
\end{array}
\end{equation}
In the last row, every vertex of $X_2$ is joined to every vertex of $X_1$,
but only $X_1$ remains on the boundary. Hence $s_2=T_1$. Restricting a colouring to the two children gives
states satisfying the corresponding row. Conversely, any two colourings
whose states satisfy that row combine to give the indicated parent state.

We proceed by induction, starting with the leaf relations above.
Write $\st$ for the parent relation and $\st_1,\st_2$ for the child
relations. At a $\U$ node we have $\st=\st_1\star\st_2$, so
Lemma~\ref{lem:add} applies. To reduce the other two operations to
the same sum, consider the involutions
\[
 P(T,s)=(T,s+T),\qquad Q(T,s)=(s,T).
\]
The map $P$ interchanges $\orb B$ and $\orb C$, while $Q$ interchanges
$\orb A$ and $\orb B$. Each fixes the other three orbits and hence
preserves both parity and sufficiency. The last two rows
of~\eqref{eq:rules} give
\begin{align*}
 P(\st)&=P(\st_1)\star P(\st_2) &&(\J),\\
 Q(\st)&=Q(\st_1)\star\st_2 &&(\Fj).
\end{align*}
Indeed, for $\J$ the two transformed outside vectors are both
$s+T_1+T_2$, and the first coordinates sum to $T_1+T_2$. For $\Fj$
we apply $Q$ only to the first child. The two pairs on the right,
$(s+T_2,T_1)$ and $(T_2,T_1)$, sum to $(s,T_1)=Q(T,s)$.
Reversing these substitutions recovers the corresponding row
of~\eqref{eq:rules}.

Lemma~\ref{lem:add} now gives sufficiency in both cases. If $\tau=0$,
the transformed relation contains $\orb O$ or both $\orb A$ and $\orb C$.
Both involutions fix $\orb O$. In the second case, applying $P$ again
sends $\orb C$ to $\orb B$, and applying $Q$ again sends $\orb A$
to $\orb B$. Thus in either case the original relation admits $s=0$.
\end{proof}

\begin{samepage}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
We have already proved necessity. Suppose the component condition holds.
Then $\sum_{v\in V(C)}\epsilon(v)=0$ for each component $C$. An isolated vertex therefore has $\epsilon(v)=0$
and may receive any colour. In every other component the root of the
decomposition is $\J$ or $\Fj$. Lemma~\ref{lem:root} gives a state
with $s=0$, so~\eqref{eq:boundary} gives the required parity of the
number of differently coloured neighbours at each vertex. Since
$\epsilon(v)=\deg_G(v)+\ell(v)$ in $\F$, this is equivalent
to~\eqref{eq:goal}. We use the same three colours in all components.
\end{proof}
\end{samepage}

\paragraph{Finding a colouring.}
Given the decomposition and $\epsilon$, compute the feasible pairs
$(T,s)$ from the leaves upwards. For each feasible pair at an internal
node, store one pair of child states satisfying~\eqref{eq:rules}.
Starting from a root state with $s=0$, follow the stored choices down
to the leaves. The first coordinate at each leaf is its colour.

There are only sixteen possible states at each node, so the work per
node is constant. A binary decomposition on $n$ vertices has $2n-1$
nodes. The algorithm therefore uses $O(n)$ time and space once the
decomposition and $\epsilon$ are given. Computing $\epsilon$ from
$\ell$ and the adjacency lists takes $O(n+|E(G)|)$ time. These bounds
exclude the time needed to find the decomposition.

\small
\pdfbookmark[1]{References}{refs}

\normalsize
\pdfbookmark[1]{AI assistance}{ai}
\section*{AI assistance}
OpenAI's GPT-6.2 Astra assisted in developing and checking the proof,
running computational tests and writing the paper.

\end{document}